\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{color}
\usepackage{microtype}
\definecolor{teal}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{rust}{gray}{0}
\usepackage[unicode,colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Supp}{\operatorname{supp}}

\newcommand{\ii}{\mathrm i}

\newcommand{\dd}{\,\mathrm d}

\newenvironment{summary}{\small\noindent{\sffamily\bfseries\color{ink}Abstract.\ }\ignorespaces}{\par\vspace{2mm}}
\allowdisplaybreaks[1]
\newcommand{\mi}{\mathcal I}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\one}{\mathbf1}
\newcommand{\co}{\operatorname{cost}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Qb}{\overline{\Q}}

\newcommand{\wrons}{\operatorname{Wr}}

\hypersetup{pdfauthor={Kevin Cui},pdftitle={One Integer Sequence for All Pole Orders: Exact Zero Sets and Field Diversity on Finite Covers}}
\begin{document}
\noindent{\raggedright\color{ink}\Large\bfseries One Integer Sequence for All Pole Orders:\\[3pt] Exact Zero Sets and Field Diversity on Finite Covers\par}
\vspace{3.3mm}{\color{teal}\hrule height .85pt}\vspace{3.4mm}
\noindent{\scshape Kevin Cui\par}\vspace{7pt}
\begin{summary}
Can a single sequence of integers mimic very general complex target sets on a finite branched cover simultaneously at every pole order, even when the exceptional algebraic loci form a countable union that can trap Zariski-dense sets of special heights? We prove that for any finite Galois cover of the projective line and any linear space of observations over the base function field, both defined over a number field, one increasing sequence of positive integers of polynomial growth realizes the exact very general divisor patterns---and hence the exact very general zero-set counts and least pole budgets---on every finite subsequence, simultaneously at all pole orders. Surprisingly, verifying the needed independence of fiber labels requires testing only a bounded number of coordinates (at most $\max(2,N(N-1))$ for a cover of degree $N$, or $\max(2,\lfloor 4N^2/3\rfloor)$ by a self-contained elementary alternative), whereas pairwise independence alone fails on arbitrarily high integer triples in an explicit $C_2^2$-cover. The proof collapses all pole orders into finitely many algebraic tests via two-prime Jacobian torsion bounds, a Brownawell--Masser Wronskian height estimate, and cocycle reconstruction, then extracts the bounded-arity criterion from confluent Vandermonde expansions of polarized logarithmic-derivative Wronskians and permanent nonvanishing. For the full function field, a single set of positive integers of natural density one suffices whenever every finite branch value has degree at most three over $\Q$: we obtain a self-contained omission bound $O(H^{2/3}(\log(2H))^{2b/3})$ in degree at most two (where $b$ counts distinct rational conjugates of finite branch values), and $O_\eps(H^{12/13+\eps})$ for every $\eps>0$ in degree at most three using a square-divisor estimate of de la Bret\`eche, Wang, and Xu. This density-one transfer bypasses joint independence via a simple-module decomposition on the Jacobian combined with an unconditional quantitative bound on repeated specialization fields in fibers of arbitrary Galois and non-Galois covers.
\end{summary}

\section{Statement of the transfer problem}
Prescribing the exact regular zero set of a function on a finite cover imposes closed algebraic conditions on the target heights whose union over all pole orders is countable and can contain Zariski-dense algebraic loci, such as torsion heights on an elliptic cover. Nevertheless, we show that one polynomial-growth sequence of positive integers realizes the exact very general complex divisor patterns on every finite subsequence simultaneously at every pole order, that a bounded number of coordinates suffices to test fiber-label independence, and that for the full function field a single density-one set of integers suffices whenever all finite branch values have degree at most three over $\Q$. To state these results precisely, we now set up the cover, observation space, and divisor patterns.

Let $\pi\colon X\to\PP^1_t$ be a finite Galois map of smooth connected complex projective curves. Let $L=\C(X)$, $K=\C(t)$, $G=\Gal(L/K)$, $N=|G|$, and let $0\ne V\subseteq L$ be a $K$-linear subspace of dimension $v$. Fix a finite $B\subset\C$ containing all finite branch values. Write
\[
 U=\C\setminus B,\quad \mi=\pi^{-1}(\infty),\quad
 T_0=\pi^{-1}(B)\cup\mi,\quad T_S=T_0\cup\pi^{-1}(S).
\]
Assume that the data, including a $K$-basis of $V$, are defined over $\Qb$. Enlarge a fixed number field $k_0$ so that the curve is geometrically connected over it, all deck transformations, all points of $T_0$ and all data are defined over it. The functions used as observations may still have arbitrary complex coefficients.

A table consists of distinct $t_i\in U$ and a choice $P_i\in X$ above each, $1\le i\le s$. The divisor patterns we test have the form
\begin{equation}\label{eq:pattern}
       A+\sum_i D_{m_i}(P_i),\qquad
       D_m(P)=\sum_{g\in G}m_g[gP],\quad A\in\Z^{T_0},\quad m_i\in\Z^G .
\end{equation}
Write $w(m)=\sum_gm_g$. A pattern occurs if it is $\Div H$ for $H\in V\setminus\{0\}$. We require total degree zero. Signed orders are allowed in the transfer theorem.

For an observation without finite poles define
\[
 Z(H)=\{t\in U:H(P)=0\text{ for some }P\mid t\},
       \qquad \co H=\max_{Q\in\mi}(-\ord_Q H).
\]
Its full regular zero set equals $S=\{t_i\}$ if each $m_i$ is nonnegative and nonzero and all finite orders in $A$ are nonnegative. For fixed $S$ and cost, there are finitely many such patterns by degree, each giving a unique line $\C H$. Write $C_S(n)$ for the number of such lines at cost exactly $n$, and $C_{s,n}$ for its very general value. For the complex inverse degree problem and eventual periodicity of the least pole budget for general targets on finite covers, see \cite{CuiInverse}.

The occurrence of any one pattern is a closed rank condition on the labelled configuration space. To see this, add multiples of the all-ones row to remove negative entries at moving points by multiplying by base functions $t-t_i$, adjusting the data over infinity. Use the remaining fixed negative part as pole allowance. In the finite-dimensional space of admissible functions in $V$ with that allowance, impose the positive orders by linear jets, using $t-t_i$ at moving points. Total degree zero forces exactness and gives uniqueness up to constants. These facts hold for every $K$-linear subspace in place of $V$.

The configuration space is irreducible, and its projection to the heights is finite. There are countably many patterns. A very general table, outside a countable union of proper closed loci, has exactly the patterns occurring on the entire labelled space. Call an unlabelled table \emph{generic for divisors} if for every choice of lifts it has this same list. The order of heights is immaterial. At an algebraic table every occurring pattern has an algebraic representative, by the same rank test in Riemann--Roch spaces.

\begin{theorem}[Integer tables]\label{th:integer}
There is an increasing sequence of positive integers of polynomial growth whose every finite subsequence is generic for divisors. Write $r$ for the size of any collection of finite branch values whose inertia subgroups normally generate $G$. All finite branch values always suffice. One can take
\begin{equation}\label{eq:size}
              t_i=O\left(i^{\max(1,r,v-2)}
                                  (\log(2i))^r\right).
\end{equation}
In particular, the numbers of lines realizing any finite subtable and the least pole budgets for such realizations agree with the very general values at every order.
\end{theorem}

\begin{theorem}[Tests on short subtables]\label{th:short}
Put $B_*=\max(2,N(N-1))$. There is a finite list of proper algebraic exceptional sets, each involving at most $\max(1,v-1)$ heights. Suppose that a table of regular integers avoids the list on all ordered subtables and that on each subtable of at most $B_*$ positions the arithmetic Galois action over $k_0$ is transitive on all tuples of lifts. Then every subtable is generic for divisors.

For $s$ integers sampled independently and uniformly from $\{1,\ldots,H\}$, the probability that a repetition, a forbidden value or a failure of the simultaneous divisor conclusion occurs is
\begin{equation}\label{eq:prob}
                 O\big((1+s)^{B_*}H^{-1/2}\log(2H)\big).
\end{equation}
The constants depend on the fixed system. Thus $s$ may grow as a small positive power of $H$.
\end{theorem}

We give one proof of a quadratic bound using the recent preprint \cite{WY}, and a second, elementary proof with the bound $\max(2,\lfloor4N^2/3\rfloor)$. The fixed-length form of \eqref{eq:prob}, and Theorem~\ref{th:integer}, require neither proof of the short-test bound. Complete independence of the table can be used in their place.

\begin{theorem}[Density one]\label{th:dense}
Suppose $V=L$ and the finite branch values have degree at most two over $\Q$. A single set of positive integers of natural density one is generic for divisors on all its finite subsets. One may omit at most
\[
               O(H^{2/3}(\log(2H))^{2b/3})
\]
integers up to $H$, where $b$ counts all distinct rational conjugates of finite branch values. For degrees at most three the result holds with loss $O_\eps(H^{12/13+\eps})$ for each $\eps>0$. If the only movable integer rows are constant, the same set works simultaneously for every $K$-linear subspace, with no field of definition required for the subspace.
\end{theorem}

There are two reasons these conclusions do not follow just by counting equations. A countable collection of exceptional algebraic loci could contain all algebraic points. On an elliptic double cover with the four branch values excluded, an extra pattern $j[P]-j[O]$ occurs at a single regular height whenever $P$ has order $j>2$ and $O$ is the point over infinity. Such heights are Zariski dense. Moreover a statement for most tables of each fixed length does not by itself produce one infinite sequence valid on every finite subset.

We first pass from arithmetic symmetries to moving divisors. A uniform estimate for conjugate ratios then produces a finite list of tests. The short-test argument in Section~\ref{sec:short} uses a different property of the same Wronskians, namely their degree in the logarithmic derivatives of independent factors. Finally, the density-one statement follows from an estimate for repeated specialization fields and a simple-module argument. The latter bypasses full joint independence.

\section{Mobility and arithmetic independence}\label{sec:mob}
A row $m$ is \emph{movable} if $D_m(P)-D_m(Q)$ is principal for all $P,Q\in X$. Write $R_m(P,Q)$ for a function with this divisor. It is unique up to constants. A row is movable exactly when $\sum_g m_g g_*$ acts as zero on $\Jac(X)$, since differences of points generate the Jacobian. Equivalently $\sum_g m_g g^*$ vanishes on regular differentials, by the tangent representation in characteristic zero.

For an intermediate field $F$ write $J=\Gal(L/F)$ and let $M_F$ be the lattice of movable rows invariant under left translation by $J$. A movable row belongs to this lattice exactly when all its ratios $R_m(P,Q)$ belong to $F$. To prove this, compare the divisors over disjoint regular fibers for one direction. For the other add a constant row to make $m$ nonnegative, which multiplies the ratios by base functions. The ratio lines vary continuously with $P$ at fixed $Q$ in the projectivization of $\mathcal L(D_m(Q))$. Indeed any limit has the desired divisor, by the argument principle after locally clearing the fixed poles and by equality of total degrees. An invariant divisor puts its line in one of the finitely many disjoint projectivized character spaces of $J$. Connectedness and $P=Q$ give the trivial character.

At a very general table every occurring row is movable. Vary one position in a pattern and divide the new function by the old. This proves constancy of $[D_m(P)]$ in the Picard variety off a finite set, hence everywhere. We use very general tables simultaneously for the finitely many intermediate subspaces considered below and their ordered subtables.

\subsection{A uniform specialization criterion}
For $P\in X$ set
\[
              E(P)=[N[P]-\pi^*[\pi(P)]]\ \in\Jac(X).
\]
We use $R=\Q[G]$, acting by pushforward of points. A table is $a$-wise independent when the image of the arithmetic action on the labels, over $k_0$, is full on any set of at most $a$ positions. To fix conventions, $g\in G$ acts on functions by $gH=H\circ g^{-1}$. An arithmetic automorphism taking $P_i$ to $g_iP_i$ sends $hP_i$ to $hg_iP_i$, so the label action is by right multiplication. The finite image is a subgroup up to using opposite group multiplication. Its uniform distribution has uniform projections onto each of the specified products.

\begin{lemma}\label{lem:uniform}
After excluding finitely many single heights, for every regular rational $t$ with transitive arithmetic action on its fiber and any $P$ over $t$, the map
\[
       R\longrightarrow\Jac(X)(\Qb)\otimes_\Z\Q,\qquad a\mapsto aE(P)
\]
has kernel exactly the ideal acting trivially on the Jacobian. The finite exclusion can be made by algebraic tests using two places of good reduction.
\end{lemma}

\begin{proof}
The kernel is a left ideal. It is a right ideal as well, since every $gP$ is an arithmetic conjugate of $P$ over $k_0$ and $E(gP)=g_*E(P)$. The semisimple algebra $R$ has finitely many simple factors. For each primitive central idempotent acting nontrivially on the Jacobian, clear denominators to obtain $u\in\Z[G]$. The morphism $P\mapsto uE(P)$ is nonconstant. Otherwise $u$ would kill all $N[P-Q]$, hence the Jacobian.

There is a common exponent $M$ for the torsion of this fixed Jacobian over extensions of $k_0$ of degree at most $N$. Indeed take two places of good reduction with different residue characteristics. At each, reduction after any such extension is injective on prime-to-residue-characteristic torsion, by the finite \'etale torsion group schemes of the abelian scheme. The possible residue degrees are at most $N$. Take the least common multiple of the orders of the reductions over the finitely many residue fields. Each primary part of a torsion point is killed using at least one place. Since $[k_0(P):k_0]\le N$, only points with $[M]uE(P)=0$ need be excluded for the chosen simple factor. There are finitely many, by nonconstancy. This proves the kernel assertion.

These exceptional points can be detected on the curve. Put
\[
            a=M(Nu-w(u)\one)+c\one\ge0
\]
with $c$ an integer sufficiently large. The exceptional condition is that $D_a(P)-c\pi^*[\infty]$ be principal. It is a rank condition with a fixed pole bound. The trivial Jacobian requires no test.
\end{proof}

\begin{remark}
There is also a height proof, in the spirit of the specialization of canonical heights \cite{Silverman}. For a symmetric ample line bundle $\Theta$ on the Jacobian, put $A_u(P)=uE(P)$. For integral $u$,
\[
      \lim_{h(\pi(P))\to\infty}
            \frac{\widehat h_\Theta(A_u(P))}{h(\pi(P))}
                      =\deg(A_u^*\Theta)/N .
\]
This follows by comparing the two heights on the curve using rational multiples of divisors with slightly different degrees and the bounded difference from canonical height. Both sides are quadratic forms in $u$. Polarization on the coordinate vectors and their pairwise sums gives matrix convergence. The limiting positive semidefinite form has rational coefficients. Its kernel is spanned by integral vectors inducing constant maps $A_u$, which are zero since $E(P)-E(Q)=N[P-Q]$. On a complementary real subspace the limit is positive definite. Thus sufficiently high points give the same kernel, uniformly in $u$. The bounded-degree argument in Lemma~\ref{lem:uniform} is sufficient for our purposes.
\end{remark}

\begin{lemma}\label{lem:pair}
On a pairwise independent table passing the finite exclusions of Lemma~\ref{lem:uniform}, every principal divisor supported on $T_S$ has movable rows.
\end{lemma}
\begin{proof}
For a pattern \eqref{eq:pattern} giving such a divisor, multiplication by $N$ gives
\[
                A_0+\sum_i m_i E(P_i)=0
                      \quad\text{in }\Jac(X)(\Qb)\otimes\Q .
\]
Rows are identified with elements of $\Z[G]$. Here $A_0$ is the class of $NA+\sum_i w(m_i)\pi^*[\infty]$ and is fixed over $k_0$. Average over the arithmetic image. Each moving term averages to zero because $\sum_g E(gP)=0$. Now average over the subgroup fixing the $i$th lift. Pairwise independence still makes every other term average to zero. Subtraction gives $m_i E(P_i)=0$. Lemma~\ref{lem:uniform} gives movability.
\end{proof}

\section{Eliminating an unbounded pole budget}\label{sec:finite}
Put $F(W)=\{u\in L:uW\subset W\}$ and $W[E]=\{h:hE\subset W\}$ for nonzero $K$-subspaces and intermediate fields. The first space is a field, by finite-dimensional injectivity of nonzero multiplication. With $F=F(W)$ put
\[
                 W^\circ=(W\setminus\{0\})\setminus
                            \bigcup_{E\supsetneq F}W[E].
\]
The removed subspaces are proper. Starting from $V$, pass recursively to each nonzero $W[E]$ in this union. The list is finite by strict decrease of dimension and Galois correspondence. Every nonzero element belongs to some $W^\circ$, and each $W^\circ$ is preserved by multiplication and division by $F^\times$. These spaces are defined over $k_0$, since the intermediate fields are invariant fields of subgroups defined there and multiplication by a basis gives linear equations.

\subsection{Ordinary and exceptional rows}
Suppose $H\in W^\circ$ has divisor \eqref{eq:pattern}, with movable rows. Fix $F=F(W)$, $J=\Gal(L/F)$, and call a row exceptional if $m_i\notin M_F$. Define
\[
  R_i(g)=R_{m_i}(gP_i,P_i),\quad R_i(1)=1,\qquad
                 H_{\mathbf g}=H\prod_i R_i(g_i),\quad\mathbf g\in G^s.
\]
Let $\Delta$ denote the arithmetic image for an integer table. If $\mathbf g\in\Delta$, then $H_{\mathbf g}$ agrees up to a scalar with an arithmetic conjugate of an algebraic representative of $H$. This follows just by comparing divisors. Hence $H_{\mathbf g}\in W^\circ$ for every such $\mathbf g$.

\begin{lemma}\label{lem:except}
Suppose $H_{\mathbf g}\in W$ for the entire product $G^s$. The number of exceptional rows is at most $\dim_F W-1$. This holds in particular for fully independent integer tables passing Lemma~\ref{lem:uniform} and for very general complex tables.
\end{lemma}
\begin{proof}
Let $A_i$ be the $F$-span of the $R_i(g)$. The $F$-span $\mathcal A$ of the product of all $A_i$ contains $1$ and satisfies $H\mathcal A\subseteq W$. Its multiplication stabilizer contains $F$ and lies in $\mathcal A$. By $H\in W^\circ$ it equals $F$. The dimension of successive product spans never decreases. If $A_i$ gives no increase, it stabilizes the preceding product span, hence the final one. Thus $A_i\subseteq F$ except at most $\dim_F W-1$ times.

If all $R_i(g)$ belong to $F$, the difference of $m_i$ and any right translate is left $J$-invariant, as seen from the divisors. Averaging over right translates shows $m_i$ itself left $J$-invariant. This proves the bound. For very general complex tables, all relabellings of an occurring pattern are realized in $W$, by the closed rank condition.
\end{proof}

\subsection{A uniform bound for relative orders}
For $H\in W^\circ$, the functions $\gamma H/H$, $\gamma\in J$, have degrees bounded linearly in the cardinality of a $G$-invariant finite set $T$ supporting $\Div H$, independently of its location. We recall the proof since we will use the same graph of functions in Section~\ref{sec:short}.

Choose a basis $a_l$ of the orthogonal complement of $W$ for $\Tr_{L/F}$ over $F$, defined over $k_0$. If $J$ is trivial the bound is immediate. Otherwise
\[
                      \sum_{\gamma\in J}\gamma(a_lH)=0 .
\]
In a single row connect the indices of each minimal $\C$-linear dependence, and take the union of the resulting graphs over $l$. This graph is connected. Indeed its components are permuted by left translation. If there were more than one, the identity component would be a proper subgroup $J'$. Each relation is a sum of minimal relations by elimination of one coefficient at a time. The restriction of the displayed relation to $J'$ would still vanish. Hence $\Tr_{L/L^{J'}}(a_lH)=0$ for every $l$. Transitivity of the trace gives $HL^{J'}\subseteq W$, a contradiction.

Let $\Sigma$ consist of $T$ together with the supports of all $\Div(\gamma a_l)$. For a minimal relation on $b+1$ functions $f_j$, omit one and form the Wronskian. This is nonzero in characteristic zero, as seen by eliminating Taylor series to distinct orders at an ordinary point. Different omissions change it by constant factors. Multiplied by the local differential to the power $u=\binom b2$, it gives a global meromorphic $u$-differential of total order $u(2g(X)-2)$. At each point of $\Sigma$ omit a member of least order. The order of the Wronskian is at least the sum of all orders less this minimum and $u$. There are no poles elsewhere. This gives the standard unit equation estimate \cite{BM}
\[
            -\sum_P\min_j\ord_P f_j
                       \le u(2g(X)-2+|\Sigma|).
\]
The left side bounds the degree of a ratio of any two members. Dividing out the fixed ratios of coefficients and following paths of length at most $|J|-1$ proves
\begin{equation}\label{eq:height}
                   \deg(\gamma H/H)\le C_W(1+|T|),\qquad \gamma\in J,
\end{equation}
with an explicit $C_W$.

\subsection{A finite list of algebraic tests}
Move all ordinary rows of $H$ to the same $Q\in\mi$, using $R_{m_i}(Q,P_i)\in F$. The result is still in $W^\circ$. Assume the number $e$ of remaining rows is at most $e_0=\dim_F W-1$. We now allow arbitrary orders at $T_0$ and reuse $H$ for this reduced function. Then $|T|\le |T_0|+Ne_0$, so \eqref{eq:height} has a fixed upper bound $C$.

For each exceptional row $m_i$ every coordinate of every difference $\gamma m_i-m_i$, $\gamma\in J$, is bounded in absolute value by $C$. Two movable rows giving the same differences are congruent modulo $M_F$. Choose one nonnegative representative $b_i$ for each possibility, writing $m_i=b_i+u_i$ with $u_i\in M_F$. One can add a multiple of $\one$ to ensure nonnegativity. These choices are finite. They can be made using integral linear equations, since movability is a linear condition on regular differentials with coefficients in a fixed number field.

Move the remaining rows to $Q$ as well, obtaining
\[
                      h=H\prod_{i=1}^e R_{m_i}(Q,P_i).
\]
This step may leave $W$. The divisor of $h$ is supported on $T_0$. The divisor of $\gamma h/h$ has each coordinate bounded in absolute value by $(1+eN)C$ since the added differences come from the bounded row differences, with at most $N$ terms meeting at a point. Hence there are finitely many tuples of relative divisors. For a fixed tuple two such $h$ have quotient transforming by a character of $J$. Fixing one representative and using all possible characters gives only finitely many classes modulo $F^\times$.

Equivalently, a finite superset of representatives can be computed without a basis for any unit lattice. For a proposed tuple of divisors choose a function $b_\gamma$ with each divisor, discarding nonprincipal ones by Riemann--Roch. Write $r_\gamma=c_\gamma b_\gamma$ for the proposed ratios. Impose
\[
                    r_{\gamma\delta}=r_\gamma\gamma(r_\delta)
\]
on the nonzero constants $c_\gamma$. The solutions differ by characters, so form a finite algebraic set. For each solution take
\[
                    h^*=\sum_{\gamma\in J}r_\gamma^{-1}\gamma(v_0)
\]
with $v_0$ in an $F$-basis of $L$ chosen to make this nonzero. Such a basis element exists by linear independence of distinct field embeddings. The cocycle identity gives $\gamma h^*=r_\gamma h^*$. Thus $h/h^*\in F^\times$ for any corresponding actual function. Extra fixed zeros and poles of $h^*$ cause no difficulty, since the compensating factor in $F$ is retained in the transfer.

For each of the finitely many tuples, membership of the reduced function in $W^\circ$ is equivalent to
\begin{equation}\label{eq:template}
               h^*\prod_{i=1}^e R_{b_i}(P_i,Q)\ \in W^\circ .
\end{equation}
The omitted factors belong to $F^\times$. The divisor of the left side is fixed apart from the indicated moving rows. First exclude the finitely many extra heights in $\Supp\Div h^*$. By the rank test for $W$ and each of the removed $W[E]$, the truth value of \eqref{eq:template} is constant on a nonempty open set. Delete the \emph{image of its complement} in the height configuration space, so the test holds for every labelling with its generic truth value. The map is finite, and that image is proper and closed. Take closures in affine space and include all coordinate permutations. These are the required finite algebraic tests, with arity at most $\max(1,v-1)$ for the whole recursion.

\begin{proposition}\label{prop:full}
Every fully independent table avoiding the finite list just constructed, including the exclusions of Lemma~\ref{lem:uniform}, is generic for divisors. More generally, the same conclusion holds if every occurring pattern has movable rows and, for any realization $H\in W^\circ$, the entire product of relabellings gives $H_{\mathbf g}\in W$.
\end{proposition}
\begin{proof}
Take a pattern and a realizing $H$ on either this table or a very general table of the same size. Choose a recursive $W^\circ$ containing it. By Lemma~\ref{lem:except} we may move all but $e\le e_0$ positions to $Q$ using multipliers in $F$. Use \eqref{eq:template} for the remaining rows. At the new positions the same test has the same truth value. Restore $h/h^*$ and the corresponding new $F$-ratios for the $u_i$. Finally move all the ordinary rows back to their new positions. The divisor changes only by moving its prescribed rows. This works in both directions, with no bound on the orders. Full arithmetic independence gives the hypotheses by Lemmas~\ref{lem:pair} and~\ref{lem:except}.
\end{proof}

\section{Short tests via logarithmic derivatives}\label{sec:short}
We show that the entire product assertion in Proposition~\ref{prop:full} follows from bounded independence. It is important to recover the specified subspace. The existence of \emph{some} linear relation among conjugate functions is only an intermediate step.

Fix a recursive $W$, write $F=F(W)$ and $J=\Gal(L/F)$, and take $H\in W^\circ$ realizing a pattern on the table. All its rows are movable by Lemma~\ref{lem:pair}. If $J$ is trivial then $W=L$ and the conclusion is immediate. In all other cases use the connected graph from Section~\ref{sec:finite}. Denote the derivation $\dd/\dd t$ by $\partial$. It commutes with all deck transformations.

\subsection{Low-order interactions}
Let $f_j=\gamma_j(a_l H)$, $1\le j\le b$, be a minimal $\C$-linear dependence from a single trace row. For $\mathbf g\in G^s$ write
\[
        f_j(\mathbf g)=f_j\prod_i\gamma_j R_i(g_i),\qquad
        T(\mathbf g)=\det\left[
          \frac{\partial^u f_j(\mathbf g)}{f_j(\mathbf g)}
                     \right]_{\substack{0\le u<b\\1\le j\le b}}.
\]
At every $\mathbf g\in\Delta$ the functions still have a complex linear dependence, since $a_l$ is defined over $k_0$ and the constant-field automorphism extends to $\C$. We may use algebraic representatives. Thus $T=0$ on $\Delta$.

Call a function on a product of interaction order at most $D$ if it is a sum of terms depending on at most $D$ positions each. The logarithmic derivative of each $f_j(\mathbf g)$ has interaction order at most one. By the recursion
\[
             P_{u+1}=\partial P_u+P_1 P_u,\qquad
             P_u=\partial^u f_j(\mathbf g)/f_j(\mathbf g),
\]
the determinant has order at most $\binom b2$. A complex-valued function of interaction order $D$ that vanishes on a $2D$-wise independent set must vanish on the full product. Its squared modulus has order at most $2D$, so its mean is unchanged. For values in $L$ apply this to each complex coordinate on a finite-dimensional space containing all summands at all choices. Thus independence of order $N(N-1)$ gives
\begin{equation}\label{eq:wrall}
                     T(\mathbf g)=0\quad\text{for every }\mathbf g .
\end{equation}

\subsection{The highest degree after grouping equal multipliers}
Partition the $b$ indices into blocks $B_c$ of sizes $b_c$, at least two blocks. In block $c$ multiply all $f_j$ by the same nonzero function $U_c$, allowing additional constant rescalings of individual columns. Write $\ell_c=\partial U_c/U_c$. Regard $\ell_c$ and each of its derivatives as formal variables of degree one, keeping the unmodified functions and derivatives as coefficients.

\begin{lemma}\label{lem:confluent}
The normalized Wronskian of the modified functions has degree at most $D'=\sum_{c<c'}b_c b_{c'}$. Its homogeneous part of degree $D'$ is, up to sign,
\begin{equation}\label{eq:confluent}
             \prod_c
                \frac{\wrons(f_j:j\in B_c)}{\prod_{j\in B_c}f_j}
                   \prod_{c<c'}(\ell_{c'}-\ell_c)^{b_c b_{c'}} .
\end{equation}
Every Wronskian in the first product is nonzero.
\end{lemma}
\begin{proof}
By the product rule the column for $j\in B_c$ is
\[
    \sum_{a=0}^{b-1}
      \left[\binom ua\,\frac{\partial^{u-a}U_c}{U_c}\right]_{0\le u<b}
                              \frac{\partial^a f_j}{f_j}.
\]
Terms with $u<a$ are zero. Within a block the selected $a$ must be distinct, since repetition gives proportional columns. Therefore the largest possible degree is $\binom b2-\sum_c\binom{b_c}2=D'$. Equality requires selecting $0,\ldots,b_c-1$ in each block. The top degree of $\partial^v U_c/U_c$ is $\ell_c^v$. Summing the within-block permutations factors off the indicated normalized Wronskians. They are nonzero since every proper subfamily is independent. The remaining columns $[\binom ua\ell_c^{u-a}]_u$ give the confluent Vandermonde. To see the normalization, apply the usual Vandermonde formula to points $\ell_c+\epsilon z_{c,j}$, divide out the within-block differences and take the limit.
\end{proof}

\subsection{Bounding the number of relevant positions}
Say position $i$ separates a pair $\gamma,\eta\in J$ if some $g\in G$ makes the corresponding entries different in
\[
           v_i(g)=\left(\frac{\partial(\gamma R_i(g))}
                                      {\gamma R_i(g)}\right)_{\gamma\in J}.
\]
This is equivalent to $\gamma m_i\ne\eta m_i$. Indeed if the logarithmic derivatives always agree, the ratios of the two functions are constant. Take divisors and average over right translates, as in Lemma~\ref{lem:except}. Conversely equality of the two translated rows makes $m_i$ invariant under $\eta^{-1}\gamma$. Its moving ratios are then fixed by this element, by the character argument of Section~\ref{sec:mob}. Thus a position is exceptional precisely when it separates some pair in $J$.

Start with all the exceptional positions. At any stage let $T_0'$ be the positions still present. Group $J$ by equality of the entries of every vector $v_i(g)$ for $i\in T_0'$. If $T_0'$ is nonempty, connectivity gives a minimal dependence $f_j$ crossing at least two blocks. Restrict the partition to this dependence and let $\mathcal P$ be its $D'$ unordered cross-block pairs. Form a matrix
\[
         M_{(\gamma,\eta),i}=w_{i,\eta}-w_{i,\gamma},
      \qquad (\gamma,\eta)\in\mathcal P,\quad i\in T_0',
\]
with $w_i$ arbitrary in the $L$-span of $v_i(g)$ for $g\in G$. Orient each pair once.

All its full-row permanents vanish. To see this, first take the actual $w_i=v_i(g_i)$ on any $D'$ distinct columns. In \eqref{eq:wrall} take successive differences between $1$ and $g_i$ in these columns, leaving all other positions at $1$. On each block the functions multiplying the original columns differ only by constants, since the logarithmic derivatives agree as functions. Each $\ell_c$ and its derivatives are sums over positions. Therefore terms below degree $D'$ drop out. By Lemma~\ref{lem:confluent}, the result is a fixed nonzero factor times the coefficient
\[
       [z_1\cdots z_{D'}]\prod_{\nu\in\mathcal P}
                 \left(\sum_{j=1}^{D'} z_j M_{\nu,i_j}\right).
\]
This is the permanent. Multilinearity extends vanishing to the claimed $L$-spans. The extension is made only after the differential terms of lower degree have been removed. Since $L$ is infinite, choose each $w_i$ off the finitely many proper hyperplanes to ensure that an entry is nonzero exactly when the position separates that pair.

Use the permanent theorem of Wu and Yang \cite[Theorem~1.3]{WY} in characteristic zero. If the union of supports of each $u$ rows has at least $2u-1$ columns, some full-row permanent is nonzero. Here, by contraposition, some $u\ge1$ rows have union of supports of size at most $2u-2$. When there are too few columns this follows just by taking all rows. Delete these positions. Every row originally had nonempty support, so at least one position is deleted. The $u$ pairs cease to be separated and cannot be charged again. On iteration, the number of exceptional positions is at most $2\binom{|J|}2$.

Projection of $\Delta$ onto those positions is now full. To realize any desired tuple, first match it on the exceptional positions by an arithmetic conjugate. All other changes multiply by elements of $F^\times$ and preserve $W^\circ$. Hence every $H_{\mathbf g}$ belongs to $W$. This verifies the hypothesis of Proposition~\ref{prop:full}.

\subsection{An elementary alternative}\label{sec:elementary}
We give an independent argument with a slightly larger constant. A matrix with $a$ rows over a field of characteristic zero, each with at least $2a-1$ nonzero entries, has a nonzero full-row permanent. View each row as a linear form in the ring $L[x_i]/(x_i^2)$. A linear form on $m$ variables with nonzero coefficients acts injectively from degree $j$ to $j+1$ when $2j<m$. Group monomials by their factors outside the support and rescale variables inside. For the sum of the $m$ variables, the matrix on the support is integral, so one can prove injectivity over $\R$. If $A$ denotes this multiplication on the squarefree basis and $A^*$ its transpose, then $A^*A-AA^*=(m-2j)\mathrm{Id}$ on degree $j$, by direct cancellation of exchanges. This proves injectivity. Multiplying the $a$ linear forms successively now gives a nonzero product. Its coefficients are the desired permanents.

In each round condition the arithmetic image on the positions previously deleted staying at $1$. This costs at most one order of independence for each fixed position, since the original marginals are uniform. Let $U'$ be the subgroup of $J$ fixing the remaining rows under left translation. The remaining multipliers lie in $L^{U'}$. The coordinates not separated by these positions are precisely the left cosets $\gamma U'$ in $J$.

Before applying the Wronskian argument again, replace each trace row by the sums on these cosets,
\[
                    f_{\gamma U'}=\sum_{u\in U'}\gamma u(a_lH).
\]
A row is either entirely zero or has no zero entries by transitivity. Discard the zero rows. The graph of minimal relations on the remaining coset coordinates is connected if $r=[J:U']>1$. Indeed a component containing $U'$ would otherwise be $J'/U'$ for a proper subgroup $J'$ containing $U'$, and the trace argument would give $HL^{J'}\subset W$. This argument also excludes all rows being discarded when $r>1$. The original arithmetic automorphisms in the conditional group multiply each coset sum by the corresponding common factor, up to an overall constant. We may therefore use the same Wronskian argument on these $r$ coordinates with independence order $r(r-1)$. This conditioning justifies use of the new relations after merging columns.

In any minimal dependence among the resulting coordinates all distinct pairs are separated by some remaining position. The vanishing-permanent argument with singleton blocks and $a=\binom b2\le\binom r2$ shows that a pair is separated by at most $2a-2$ remaining positions. If $a=1$ this gives an immediate contradiction. Otherwise delete the positions separating that pair. The subgroup fixing all remaining rows grows strictly, so its index is at most $\lfloor r/2\rfloor$. Repeating, both the total deletions and the order of independence needed throughout are bounded by
\[
       \sum_{j\ge0}\lfloor N/2^j\rfloor(\lfloor N/2^j\rfloor-1)
                         \le 4N^2/3.
\]
Pairwise independence is imposed in all cases to start Lemma~\ref{lem:pair}. Matching the exceptional positions as before proves the asserted elementary alternative.

\section{Integer sampling and polynomial size}\label{sec:sampling}
For fixed $s$, take $s$ independent variables on the base. The product cover over $k_0$ is geometrically connected with group $G^s$. View its function field as a finite extension over $\Q(t_1,\ldots,t_s)$ and take a normal closure. At an unramified specialization retaining the entire arithmetic group, the subgroup fixing $k_0$ acts transitively on the tuples of lifts. Indeed, on the finite \'etale locus, the full group acts transitively on all the sheets including the choices of embedding of $k_0$. The stabilizer of that embedding is transitive within its block. Since deck transformations commute with this action, transitivity on the block gives all simultaneous right translations.

By quantitative Hilbert irreducibility in its integral form over $\Q$ \cite[Theorem~1.2]{Zywina}, at most $O_s(H^{s-1/2}\log(2H))$ tuples in the integer box fail to retain the full group. A fixed proper algebraic locus accounts for $O_s(H^{s-1})$ tuples, by induction on the number of variables. This proves the fixed-length result simultaneously at all pole orders. To obtain \eqref{eq:prob}, apply these estimates to all subtables of sizes at most $B_*$, using the finite list of algebraic tests as well. The number of arities is fixed and their maximum also bounds $\max(1,v-1)$. A union bound proves Theorem~\ref{th:short}, including all subsets of the original table.\hfill$\square$

\subsection{Selecting infinitely many integers}
We prove Theorem~\ref{th:integer} with full arithmetic independence on every finite subset. For each exceptional algebraic set choose a nonzero polynomial vanishing on it. Include all variable permutations. For each of these polynomials in two or more variables, include one nonzero coefficient in its expansion in the last variable, now a polynomial of lower arity. Repeat down to one variable, always including permutations. If the previous choices pass this list, every test on adding a new position forbids only boundedly many new values per subtuple of old positions. Including repetitions, the number forbidden at step $i$ is $O(i^{\max(1,v-2)})$.

Let $\beta_1,\ldots,\beta_r$ be the selected branch values. We can translate the height by an integer to avoid zero among all finite branch points. Outside a fixed finite set of bad primes, we use the following specialization inertia theorem \cite[Section~2.2]{Legrand}. If the integer $t$ meets $\beta_j$ at a prime of $k_0$ with valuation exactly one, the inertia in the specialization is conjugate to the original inertia there. If $t$ meets no branch value, the specialization is unramified at this good prime.

Let $L_t$ be the extension of $k_0$ generated by all lifts at $t$. Suppose it has group $G$, and for each $j$ such a prime has been found unramified in the previous compositum. The intersection of $L_t$ with that compositum is Galois over $k_0$. Its corresponding quotient of $G$ kills all the selected inertia groups up to conjugacy, and hence is trivial. These Galois extensions are therefore linearly disjoint. The old and new labels can be changed independently. Notice that the full-group condition here is tested for just the original cover, over a fixed field.

Put $E=\max(1,r,v-2)$. At step $i$ set $l=i+i_0$ and use the scales
\[
                     X_l=C l^E(\log l)^r,\qquad Y_l=A l\log l .
\]
We choose in $(X_l/2,X_l]$, without requiring the selection order to be increasing. The constants $A,C,i_0$ will be fixed sufficiently large in this order. Choose a fixed nonzero integral polynomial $P$ by taking the product of the norms to $\Q$ of $a(T-\beta)$ over all finite branch points, with $a$ clearing denominators. At a good rational prime not dividing $P(t)$, no prime above it sees ramification at $t$.

Among primes of $[Y_l,2Y_l]$ splitting completely in a fixed normal closure of $k_0$, Chebotarev's theorem gives asymptotically a positive constant times $Al$ choices. Each $0<t\le X_l$ with $P(t)\ne0$ eliminates at most
\[
                         \frac{\log |P(t)|}{\log Y_l}\le C_0
\]
primes by divisibility. We can take a fixed $C_0>E\deg P+1$, once $i_0$ is large, independently of the earlier choices of $A,C$. After excluding primes dividing old values and the fixed bad primes there remain $\gg l$ choices.

Choose $r$ distinct primes $\ell_j$ from these, and fix a place of $k_0$ above each. Complete splitting makes intersection with $\beta_j$ at that place a single congruence modulo $\ell_j$. Intersection of order one forbids just one lift modulo $\ell_j^2$. With $M=\prod_j\ell_j$, the count of candidates from the Chinese remainder theorem is at least
\[
              \frac{X_l}{2M}\left(1-\sum_j\ell_j^{-1}\right)-(r+1)
                      \ \ge\ \frac{X_l}{4M}
\]
if $C$ and $i_0$ are large enough. The last inequality uses $E\ge r$. Each candidate occurs for at most $\max(1,C_0)^r$ ordered prime tuples. Summing over the $\gg l^r$ tuples leaves at least $c_1 X_l/(\log l)^r=c_1 C l^E$ distinct candidates with $c_1>0$ fixed before choosing $C$. For $r=0$ simply take the interval.

For the original one-variable cover, quantitative Hilbert irreducibility excludes at most $O(\sqrt{X_l}\log(2X_l))=o(l^E)$ candidates after $C$ is fixed. The finite algebraic tests and repetitions exclude at most $C_2 l^E$ with $C_2$ independent of $C$. Take $c_1 C>2C_2$ and then take $i_0$ large. Induction gives an infinite collection. Sorting it preserves the tests, and the $i$th smallest value is at most $X_{i+i_0}$. This proves \eqref{eq:size} and Theorem~\ref{th:integer}.\hfill$\square$

\begin{corollary}\label{cor:abelian}
In \eqref{eq:size} one may take $r$ to be the number of finite inertia groups needed to generate the abelianization of $G$. One may also replace $v-2$ by $\max_W(\dim_{F(W)}W-2)$ over the recursive subspaces.
\end{corollary}
\begin{proof}
The second change is immediate from the actual arities in Section~\ref{sec:finite}. For the first, any nontrivial intersection with the old compositum has a nontrivial simple Galois quotient. The abelian simple quotients are excluded by the chosen new inertia primes. A surjection of the old direct product onto a nonabelian simple group factors through a single factor, since the images of the factors are commuting normal subgroups. It thus suffices to exclude equality of any nonabelian simple specialization quotient at the new position with any such quotient at a previous position. Different quotients may have to be compared.

For each fixed nonabelian simple quotient cover the number of points above infinity is at least three. Otherwise a cyclic inertia group would have index at most two. The uniform bound for integral points of bounded field degree on an affine curve with at least three points at infinity, due to Corvaja and Zannier, applies in the form explained in \cite[proof of Proposition~3.4]{HO}. Indeed off infinity the map is finite, so coordinates can be chosen integral over the base polynomial ring outside finitely many primes. Thus each prescribed specialization field of this quotient occurs for at most a bounded number of integer parameters. See also the disjointness argument in \cite[Section~13]{Inertia}. Since there are finitely many quotients and all fields in this comparison have bounded degree, the extra exclusions number only $O(i)$ at step $i$, absorbed by the choice of $C$ above.
\end{proof}

\begin{remark}
For $x^2=t$, full joint independence requires independent square classes. If the first $i$ positive integers selected are at most $X$, they use at most $\pi(X)$ primes, hence $i\le\pi(X)$. The order $i\log(2i)$ in \eqref{eq:size} is then necessary by the prime number theorem. This is a lower bound for the additional independence requirement. Genericity of divisor patterns alone can require less.
\end{remark}

\section{A bound for repeated specialization fields}\label{sec:repeat}
The argument here uses ramification in each field. We distinguish the number of distinct fields from the degree of their compositum. The latter can behave quite differently, as discussed by Bilu and Luca \cite{BL}.

Choose a set $A$ of finite branch values. Let $b$ be the number of distinct elements of their union of Galois orbits over $\Q$. Assume $b\ge2$ and that $A$ has the following property, where $e_\alpha$ is the geometric inertia order:
\begin{equation}\label{eq:up}
   \alpha\in A,\quad\beta\text{ a finite branch value},\quad
             e_\alpha\mid e_\beta\quad\Longrightarrow\quad \beta\in A.
\end{equation}
The full set always satisfies \eqref{eq:up}. No degree restriction on omitted values is needed.

\begin{theorem}\label{th:repeat}
If every element of $A$ has degree at most two over $\Q$, then among the regular integers $1\le t\le H$ the number of distinct fields $L_t$ over $k_0$ is
\begin{equation}\label{eq:fields}
                H-O\left(H^{2/3}\log^{2b/3}(2H)\right).
\end{equation}
For degrees at most three the conclusion holds with loss $O_\eps(H^{12/13+\eps})$ for each $\eps>0$, using \cite[Proposition~3.6]{BWX}. In either case keeping first occurrences gives a single set with these bounds in every prefix.
\end{theorem}

For square classes, Cutter, Granville and Tucker \cite{CGT} study fixed-ratio equations and large square parts. For a separable quadratic polynomial over $\Z$, the stronger $O(\sqrt H)$ bound on off-diagonal square-product pairs is due to de la Bret\`eche, Wang and Xu \cite[Proposition~5.1]{BWX}. Bilu and Luca \cite[Theorem~1.5]{BL} give a linear lower bound for the field count of geometrically abelian covers with rational critical values. Hasson and Obus \cite{HO} give reductions and conditional results. Recovering branch-polynomial data from ramification also features in \cite[proof of Theorem~16]{Inertia}. Here the group is unrestricted. We estimate the loss from a main term of $H$. One rational finite branch value alone cannot ensure this, as $z^2=t$ gives density $6/\pi^2$ over $\Q$.

\begin{proof}
Enlarge the fixed field of constants if necessary. A lower bound after doing so suffices. After an integral translation we may suppose that no finite branch
value is zero. This changes the height interval by a bounded
number of endpoints. Fix a positive integer $D$ clearing
denominators of the branch values in $A$. Let $P(T)\in\Z[T]$ be monic with simple roots the distinct rational conjugates of the $D\alpha$ for $\alpha\in A$. Put $n_t=P(Dt)$, positive and increasing beyond a fixed range.

\paragraph{The implication from inertia.}
Apart from a fixed finite set of rational primes, we have
\begin{equation}\label{eq:inert}
    L_x=L_y,\quad \ell\parallel n_x
                            \quad\Longrightarrow\quad \ell\mid n_y.
\end{equation}
Indeed, exclude all primes of bad reduction, collisions, denominators, ramification of constants and divisors of the group order. A simple root of the corresponding irreducible factor modulo $\ell$ gives a degree-one place of the field of an actual $\alpha\in A$, with intersection order one, by Hensel lifting. Extend it to the constants. The order stays one. The specialization inertia theorem \cite[Section~2.2.3]{Legrand} gives inertia order $e_\alpha$ there. At the same place $y$ must meet some finite branch value $\beta$, since integer parameters avoid infinity. Its inertia order is $e_\beta/\gcd(e_\beta,h)$ for intersection order $h$. By \eqref{eq:up}, $\beta\in A$. This proves \eqref{eq:inert} in either direction.

\paragraph{Uniform control of squarefull parts.}
Let $b_t=\prod_\ell\ell^{\lfloor\nu_\ell(n_t)/2\rfloor}$ and $U_t$ be the product of the full prime powers in $n_t$ with exponent at least two. Thus $b_t^2\le U_t\le b_t^3$. When all the selected degrees are at most two, for $2\le B_0\le X^{1/2}$ we claim
\begin{equation}\label{eq:tail}
 \#\{X<t\le2X:U_t>B_0^2\}
       \ll (X/B_0)\log^{b-1}(2B_0)+B_0^2+X^{2/3}\log(2X).
\end{equation}
We give the details to keep track of logarithmic losses. The number of roots of $P(DT)$ modulo $m$ is $O_P(b^{\omega(m)})$, with the constant also depending on $D$. At a good prime use simple lifting. For an exceptional prime with valuation $v$ in the resultant of $P(DT)$ and its derivative, roots modulo $\ell^h$ for $h>2v$ have derivative valuation at most $v$. Hensel lifting gives agreement with an actual local root modulo $\ell^{h-v}$, a bounded number of possibilities. Use the Chinese remainder theorem. We will use
\[
 \sum_{l\le Z}b^{\omega(l)}\ll Z\log^{b-1}(2Z),\qquad
 \sum_{\substack{m\le Z\\m\ {\rm squarefull}}}b^{\omega(m)}
                          \ll\sqrt Z\log^{b-1}(2Z).
\]
For the first bound dominate by the ordered $b$-fold divisor function and sum reciprocals of the first $b-1$ factors. For the second write $m=u^2v^3$ with $v$ squarefree and use convergence of $\sum_v b^{\omega(v)}v^{-3/2}$. Both arguments work with $b$ replaced by any positive integer.

First suppose $b_t>B_0$. Prime factors $\ell>B_0$ of $b_t$ up to $X^{2/3}$ cost $O(X/B_0+X^{2/3})$ by counting modulo $\ell^2$. For larger $\ell$, its square must divide the value of one fixed irreducible quadratic $T^2+aT+c$ at $Dt$, as there are only finitely many factors and the linear ones are too small. Thus
\[
                 (2Dt+a)^2-M(2\ell)^2=a^2-4c=\Delta\ne0,
                  \qquad 1\le M\ll X^{2/3}.
\]
For square $M$ use factorization of $\Delta$. Otherwise $\xi=2Dt+a+2\ell\sqrt M$ generates an ideal dividing $(\Delta)$ in a real quadratic field. There are $O_\Delta(1)$ such ideals uniformly in the field. For a fixed ideal successive positive $\xi$ have ratio a norm-one unit greater than one, at least $(3+\sqrt5)/2$ by its integral trace. Since $1\le\xi\ll X$, this costs $O_\Delta(\log(2X))$ per $M$.

If all prime factors of $b_t$ are at most $B_0$, choose a minimal divisor $l>B_0$ of $b_t$ under divisibility. If $l$ has two prime factors with multiplicity, then $l\le B_0^2$ and the number of roots modulo $l^2$ is bounded. For $h\ge3$ factors, multiplying the $h$ inequalities obtained by deleting a factor gives $l^{h-1}\le B_0^h$, hence $l\le B_0^{3/2}$. Sum the residue counts with weight $X/l^2+1$. The first terms contribute $O((X/B_0)\log^{b-1}(2B_0))$ by dyadic summation. The second contribute $O(B_0^2+B_0^{3/2}\log^{b-1}(2B_0))=O_b(B_0^2)$.

Finally if $b_t\le B_0$ but $U_t>B_0^2$, count $U_t\mid n_t$ for squarefull integers in $(B_0^2,B_0^3]$. The second summatory bound with weights $X/m+1$ costs $O((X/B_0+B_0^{3/2})\log^{b-1}(2B_0))$. This proves \eqref{eq:tail}.

\paragraph{Counting ratios.}
Write $n_x/n_y=a/b'$ in lowest terms. If $L_x=L_y$, \eqref{eq:inert} gives
\begin{equation}\label{eq:ratio}
                         a\mid C U_x,\qquad b'\mid C U_y
\end{equation}
for a constant $C$, the product of the excluded primes. When $U_x\le B_0^2$ there are $O(B_0\log(2B_0))$ candidate numerators. Remove a factor of $C$. For the remaining $a'$ the least squarefull multiple is
\[
                     m=\prod_{\ell\mid a'}\ell^{\max(2,\nu_\ell(a'))}.
\]
It divides $U_x$, and at most $2^{\omega(m)}$ choices give the same $m$. Apply the second summatory bound with weight two. The denominator is treated identically.

\paragraph{Lattice points for one fixed ratio.}
For $X\le Y$ sufficiently large, any fixed $0<c<1$ gives
\begin{equation}\label{eq:lattice}
 \#\{X<x\le2X,\ Y<y\le2Y:\ n_x/n_y=c^b\}\ll (Y/X)^{1/3},
\end{equation}
uniformly in $c$. Center at the mean $\mu$ of the roots. Put $Q(z)=P(z+\mu)$, $u=Dx-\mu$, $v=Dy-\mu$. The positive root $\phi(z)=Q(z)^{1/b}$ has $\phi'=1+O(z^{-2})$ and $\phi''=O(z^{-3})$ by expansion at infinity. The relevant arc is $u=\psi(v)=\phi^{-1}(c\phi(v))$, with $c\asymp X/Y$. It has
\[
            \psi'=O(X/Y),\qquad
            \psi''=\frac{c\phi''(v)-\phi''(u)(\psi')^2}{\phi'(u)}
                         =O(1/(XY^2)).
\]
Split the $v$ interval into pieces of length at most $\delta(XY^2)^{1/3}$. Three points on any piece span a triangle of area $O(\delta^3)$ by the second derivative bound. Differences lie in the fixed integer lattice. For $\delta$ sufficiently small all points on each piece are collinear. A line through two points has positive slope. No such line $u=av+c_0$ lies in the curve, as the two highest coefficients of $Q(av+c_0)=c^bQ(v)$ would give $a=c$, $c_0=0$, and some lower nonzero coefficient would give $c=1$. Such a coefficient exists since $b\ge2$ and $Q$ has simple roots. Thus there are at most $b$ points on a piece, proving \eqref{eq:lattice}.

\paragraph{Balancing the losses.}
Put $L_H=\log(2H)$, disregard $O(H^{2/3})$ initial heights, and in the remaining dyadic intervals $(X,2X]$ keep only heights with $U_t\le B_X^2$, where
\[
         B_X=H^{1/3}(X/H)^{1/2}L_H^\lambda,\qquad
                                   \lambda=(b-3)/3.
\]
These cutoffs lie in the range of \eqref{eq:tail} for large $H$. Summing that estimate geometrically costs $O(H^{2/3}(L_H^{b-1-\lambda}+L_H^{2\lambda}+L_H))$. For $X\le Y$ the retained pairs $x<y$ with equal fields number at most
\[
         O\left((Y/X)^{1/3}B_XB_Y L_H^2\right)
       = O\left(H^{2/3} L_H^{2\lambda+2}
                                (X/H)^{1/6}(Y/H)^{5/6}\right).
\]
Both scales sum geometrically. Since $b-1-\lambda=2\lambda+2=2b/3$, this proves \eqref{eq:fields}. Only pairs among retained heights were counted. A discarded height can cost at most one distinct field in the lower bound. The first occurrence rule is independent of the cutoffs.

For factors of degree at most three, note that $P(DT)\in\Z[T]$ is separable of degree $b\ge2$ with all irreducible factors of degree at most three. By \cite[Proposition~3.6]{BWX}, for every $\delta_0<1/13$ the square-divisor bound $\#\{1\le t\le H: b_t>H^{1/2}\}=O_{\delta_0}(H^{1-\delta_0})$ holds; hence discarding all $t\le H$ with $b_t>H^{1/2}$ costs $O_\eps(H^{12/13+\eps})$ for every $\eps>0$. To estimate $B_X<b_t\le H^{1/2}$ sum the modular bounds directly for $l$ in that range with weight $X/l^2+1$. The cost per scale is $O((X/B_X+H^{1/2})L_H^{b-1})$. For $b_t\le B_X$ use the same squarefull count and ratio argument. These losses are absorbed by the previous one.
\end{proof}

\begin{corollary}
The estimate also holds for the fields generated by one point in each fiber of a geometrically connected, possibly non-Galois cover defined over a number field, under the same hypotheses on the branch values and inertia orders in its geometric Galois closure. The cubic variant applies as well. Points may be chosen arbitrarily. One can count up to isomorphism over the ground field.
\end{corollary}
\begin{proof}
Enlarge the ground number field $k$ by a fixed finite normal extension $k_0/k$ to define the geometric Galois closure, its action and the maps. The closure has the same branch set. Discard the non-full specializations, which number $O(\sqrt H\log(2H))$. At a remaining position $t$ the specialized group acts faithfully and transitively on the original fiber. The normal closure of $k_0(y_t)$ over $k_0$ for any point $y_t$ in the fiber is therefore the whole specialized splitting field $L_t$, since the point stabilizer has trivial core. Suppose $k(y_{t_1})$ and $k(y_{t_2})$ are isomorphic over $k$, and extend this isomorphism to $\sigma\in\Gal(\Qb/k)$. Since $k_0/k$ is normal, $\sigma(k_0)=k_0$ and hence $\sigma(k_0(y_{t_1}))=k_0(y_{t_2})$; taking normal closures over $k_0$ gives $\sigma(L_{t_1})=L_{t_2}$. Because the cover is defined over $k$ and $k_0/k$ is normal, $L_{t_1}$ is the compositum of $k_0$ with the splitting field over $k$ of the fiber above $t_1$, so $L_{t_1}$ is normal over $k$. Thus $\sigma(L_{t_1})=L_{t_1}$, yielding $L_{t_1}=L_{t_2}$. Hence the asserted lower bound follows from \eqref{eq:fields}.
\end{proof}

\section{One density-one set for all finite subsets}\label{sec:dens}
We prove Theorem~\ref{th:dense}. For each primitive central idempotent $e$ of $\Q[G]$ acting nontrivially on the Jacobian put
\[
                     N_e=\{g\in G:eg=e\},\qquad Y_e=X/N_e.
\]
This is the kernel of the right action on the simple algebra $eR$, and is normal. The quotient curve $Y_e$ has positive genus, since a nonzero differential in the corresponding isotypic part is invariant under $N_e$ and descends to the quotient. By Riemann--Hurwitz there must be at least two finite branch values. They are among the original ones.

Apply Theorem~\ref{th:repeat} to each $Y_e$ and intersect the sets retaining the first occurrences of fields. Also remove positions failing full single-fiber transitivity or Lemma~\ref{lem:uniform}. The total loss is within the claimed bound. Choose any finite set of the remaining values, with arbitrary lifts $P_i$. The joint arithmetic action on these fibers need not be a direct product.

By Lemma~\ref{lem:uniform}, $eR E(P_i)$ realizes the right regular module of the simple algebra $eR$ pulled back through the $i$th arithmetic action. All its simple constituents are isomorphic, and their common kernel fixes exactly the specialization field of $Y_e$ at $t_i$. Indeed the map $a\mapsto aE(P_i)$ is injective on $eR$, the single-fiber action is full, and a simple module for a simple algebra is faithful as an algebra module. Thus for a fixed $e$ distinct $i$ give disjoint sets of simple constituents, by distinctness of their kernels. None is trivial because the invariant part of the Jacobian has zero tangent space.

In the relation $A_0+\sum_i m_i E(P_i)=0$ from Lemma~\ref{lem:pair}, first apply $e$, which commutes with the arithmetic action. Semisimplicity for the finite joint image gives $e m_i E(P_i)=0$ for every $i$. This holds for each relevant $e$, so every row is movable. In $L$ the ratios can be used freely to transfer any pattern to any new labelled positions of the same size. Conversely the very general patterns always occur everywhere. If all movable rows are constant, the transferring ratios are already in $K$. The argument applies to any $K$-subspace, even one defined with transcendental constants. This proves Theorem~\ref{th:dense}.\hfill$\square$

\begin{example}[A limit on density one]
Let $t=z^4$ and take $V=K+Kz+Kz^2$, with $B=\{0\}$. For $u>0$ and $\alpha^4=u$,
\[
                         (z-\alpha)^3(z+3\alpha)
\]
has its $z^3$ coefficient zero and gives the regular heights $u,81u$. The indicated divisor pattern would force the same ratio of heights in any realization, by comparing the coefficient of $z^3$. Thus it is absent at very general pairs. Any density-one set of positive integers contains such pairs. This precludes Theorem~\ref{th:dense} for arbitrary subspaces. All very general patterns survive at the special pair, so the new pattern increases the actual count as well.
\end{example}

\section{Pairwise independence can fail for subspaces}
We give arbitrarily high integer triples passing every pairwise independence test and avoiding any prescribed finite list of proper algebraic conditions on one or two heights, but with extra classes at cost two. This explains why Lemma~\ref{lem:pair} alone does not settle the transfer problem for an arbitrary $V$.

Put
\[
             u^2=\frac{t}{t-1},\qquad v^2=\frac{t-1}{t-2},
        \qquad w=uv,\qquad V=K+Ku+Kv .
\]
The field $L=K(u,v)$ has group $C_2^2$ by the valuations at $0,2$. Take $B=\{0,1,2\}$. All special labels can be defined over $\Q(\ii,\sqrt2)$. We allow any fixed enlargement $k_0$.

Choose distinct integers $x,y,z>2$ with
\begin{equation}\label{eq:triple}
                \frac{x}{x-1}\frac{y-1}{y-2}=\frac z{z-2}.
\end{equation}
Take either square root $\alpha$ of $x/(x-1)$ and either square root $\beta$ of $(y-1)/(y-2)$. Set $\gamma=\alpha\beta$ and consider
\[
               H=(t-1)(t-2)(u-\alpha)(v-\beta)(w-\gamma).
\]
The coefficient of $w$ in the last product is $\alpha\beta-\gamma=0$. Each factor with a root variable vanishes on exactly two points above its required height and nowhere else at regular heights. At $t=1$ the prefactor has order two and only the $u$ factor has a pole, of order one. At $t=2$ the prefactor cancels the two simple poles of $v,w$. There is no zero or pole over $0$. At each of the four points at infinity the pole order is exactly two. The assumption $x>2$ ensures $\alpha^2\ne2$.

For a general triple the identical labelled divisor pattern is realized in $L$ by the displayed product with the three independently chosen roots, since the orders just computed persist. The observation line is unique, so membership in $V$ would force \eqref{eq:triple}. Thus all four choices of the two signs give extra classes on the special table. Conversely the very general patterns remain realizable by the closed rank condition. Hence $C_S(2)\ge C_{3,2}+4$, where these counts have the meaning in Section~1.

For arbitrarily high examples take integers $a\ge3$, $b\ge2$ and set
\[
        D=(a+1)b-1,\quad E=ab-1,\qquad
                x=aD,\qquad y=(a+1)b+1,\qquad z=2ab .
\]
Then $x>z>y>2$, $x-1=(a+1)E$, and \eqref{eq:triple} holds. Any pair of these functions of $(a,b)$ is dominant. Indeed from $x,y$ recover $a=x/(y-2)$, from $y,z$ recover $b=y-1-z/2$, and from $x,z$ recover $a=(x-z/2)/(z/2-1)$. The other parameter follows immediately in each case.

The six square classes defining the three fibers in order are represented by
\[
  aD(a+1)E,\quad(a+1)E A,\quad B'(a+1)b,\quad
          (a+1)bD,\quad2abC,\quad2CE,
\]
where $A=aD-2$, $B'=(a+1)b+1$ and $C=2ab-1$. For each of $A,B',C,D,E$ choose a different sufficiently large odd prime unramified in $k_0$. Impose $a\equiv3$ modulo the square of each prime. The five expressions then reduce to
\[
                       12b-5,\quad 4b+1,\quad 6b-1,\quad
                                    4b-1,\quad 3b-1 .
\]
They have distinct nonzero rational roots. At each selected prime arrange that only its assigned expression is divisible, with valuation one, and that $2a(a+1)b$ is a unit. These congruences are simultaneous by the Chinese remainder theorem.

If a product of the six classes with exponents $e_j\in\mathbb F_2$ is a square over $k_0$, the five valuations force
\[
              e_2=e_3=0,\qquad e_5=e_6,\qquad
                         e_1=e_4,\qquad e_1=e_6 .
\]
The only nontrivial relation is the one in \eqref{eq:triple}, involving all three positions. Thus every pair of fibers has the full label action. The allowed parameter lattice is Zariski dense even after imposing any fixed lower bound on the two parameters. By the pairwise dominance already checked, it avoids any finite list of single and pair conditions at some arbitrarily high triples.

As a small instance over $\Q(\ii,\sqrt2)$, take $a=3,b=4$, giving $45,17,24$. The valuations at $43,17,23,5,11$ give the five independent checks above. The example concerns the specified subspace. Every individual moving row already has the required divisor equivalence.

\section{Limits of the result}
The transfer statements concern complex observation lines at integer targets. They do not force the coefficients of such a line to be rational. The size bound on $t_i$ controls the height of individual targets and does not bound the bit complexity of the entire realizing function. The finite tests can be very large, and the proof gives only coarse bounds on the order of independence required. The preceding example forces at least three positions in general when the exceptional algebraic tests have the indicated arity. Determining optimal orders for particular groups remains open here.

\par\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, checks,
and preparation of the manuscript. The author assumes responsibility
for all mathematical content and claims.
\par
\end{document}